\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}[1]{\lVert #1\rVert_1}
\newcommand{\two}[1]{\lVert #1\rVert_2}
\newcommand{\av}[1]{\lVert #1\rVert_{\mathrm{av}}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\boxset}[2]{\{0,\ldots,#1-1\}^{#2}}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={A union obstruction for bi-Lipschitz embeddings into L1}}
\title{A union obstruction for bi-Lipschitz embeddings into \(L_1\)}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We construct two finite-dimensional normed subspaces of a common normed
space, each within distortion \(3\) of an \(\ell_1\) space, whose union
has arbitrarily large \(L_1\)-distortion. Joining a sequence of these
examples at the origin gives a single counterexample to both questions
in Ostrovskii and Randrianantoanina's Problem~1.9 for \(p=1\).
The obstruction comes from two different representations of the same
Euclidean space by bilinear sign sums. Averaging over finite boxes
makes the obstruction apply to arbitrary nonlinear embeddings.
\end{abstract}

\section{The result}

For a metric space \(Y\) let \(c_1(Y)\) be the infimum of
\(\Lip(f)\Lip(f^{-1})\) over all bi-Lipschitz embeddings
\(f\) of \(Y\) into real \(L_1(\Omega,\Sigma,\mu)\), where the measure
space is arbitrary and \(f^{-1}\) is defined on \(f(Y)\).
We take the value \(+\infty\) when there is no such embedding and
the value \(1\) for spaces of at most one point.

\begin{theorem}\label{thm:main}
For every power of two \(m\ge 2\) there is a finite-dimensional
normed space containing two linear subspaces \(A_m,B_m\) with
\[
 c_1(A_m),c_1(B_m)\le 3,\qquad
 c_1(A_m\cup B_m)\ge \tfrac13 m^{1/4}.
\]
There is also a metric space \(X=A\cup B\) with \(c_1(A),c_1(B)\le 3\)
and \(c_1(X)=+\infty\).
\end{theorem}

All subsets have their inherited distances. Thus both questions
in \cite[Problem~1.9, p.~3]{OR} have negative answers for \(p=1\).
The failure of a uniform bound occurs already at the pair of upper
bounds \((3,3)\). We make no claim that either piece embeds isometrically.

The two subspaces will meet along a copy of \(\R^n\).
In each piece, a unit step in a coordinate of \(\R^n\) is a vector
of signs. The two resulting sign matrices have small inner products
between rows from different matrices. If an embedding were linear
on each piece, its values on the intersection would therefore satisfy
a strong upper bound. To treat arbitrary embeddings we use two scales
of averaging. A small box in each piece makes a sign step behave like
a sum of coordinate steps. A larger box in the intersection makes
the two descriptions of that step agree up to a small error.
Long coordinate segments then detect the lower Lipschitz bound.

\section{Two representations and their quotient}

Fix \(m\) as in Theorem~\ref{thm:main}, and put \(n=m^2\) and
\(N=2^{2m}\). Write \(E=\R^{m\times m}=\R^n\), with its Euclidean
norm, and \(Y=\R^N\) with
\(\av{y}=N^{-1}\sum_{r=1}^N |y_r|\).
Let \(H\) be an \(m\times m\) sign matrix with \(H^\top H=mI\).
Starting from \((1)\), such matrices are obtained by iterating
\[
 H\longmapsto \begin{pmatrix}H&H\\ H&-H\end{pmatrix},
\]
as block multiplication verifies.
Index the rows of two \(N\times n\) matrices \(U_1,U_2\) by pairs
\((s,t)\) of sign vectors of length \(m\), and their columns by
pairs \((i,j)\) in \(\{1,\ldots,m\}^2\). Set
\[
 (U_1)_{(s,t),(i,j)}=s_i t_j,\qquad
 (U_2)_{(s,t),(i,j)}=H_{ij}s_i t_j .
\]

\begin{lemma}\label{lem:signs}
For \(h=1,2\) and \(x\in E\),
\begin{equation}\label{eq:equiv}
 \tfrac13\two{x}\le\av{U_h x}\le\two{x}.
\end{equation}
Writing \(R_{hr}\) for row \(r\) of \(U_h\), we have
\begin{equation}\label{eq:cross}
 |\langle R_{1r},R_{2q}\rangle|\le m^{3/2}
 \quad (1\le r,q\le N).
\end{equation}
\end{lemma}

\begin{proof}
Take independent uniform signs in \(s,t\) and set \(Z=\sum_{i,j}x_{ij}s_i t_j\).
Orthogonality gives \(\E Z^2=\two{x}^2\). For independent uniform
signs \(\varepsilon_i\), expansion gives
\[
 \E\Big(\sum_i c_i\varepsilon_i\Big)^4
 =\sum_i c_i^4+6\sum_{i<j}c_i^2c_j^2
 \le 3\Big(\sum_i c_i^2\Big)^2.
\]
Put \(b_i=\sum_j x_{ij}t_j\). Applying this estimate to the \(s\)
variables, then using Cauchy--Schwarz and the same estimate for
the \(t\) variables, gives
\[
 \E Z^4
 \le 3\sum_{i,l}\E(b_i^2b_l^2)
 \le 3\Big(\sum_i(\E b_i^4)^{1/2}\Big)^2
 \le 9\two{x}^4.
\]
H\"older's inequality gives
\(\E Z^2\le(\E|Z|)^{2/3}(\E Z^4)^{1/3}\).
Together with \(\E|Z|\le(\E Z^2)^{1/2}\) this proves
\eqref{eq:equiv} for \(U_1\), with \(x=0\) immediate.
Replacing \(x_{ij}\) by \(H_{ij}x_{ij}\) preserves the Euclidean norm
and proves the estimate for \(U_2\).
Every cross inner product equals \(a^\top H b\) for sign vectors
\(a,b\) obtained by coordinatewise multiplication. Since
\(\two{a}=\sqrt m\) and \(\two{Hb}=m\), this proves \eqref{eq:cross}.
\end{proof}

Form the normed quotient
\[
 Q=(Y\oplus_1 Y)/\{(U_1z,-U_2z):z\in E\}.
\]
The denominator is a closed subspace by finite dimensionality.
Write \(j_1(y)=[(y,0)]\), \(j_2(y)=[(0,y)]\), and put
\(A_m=j_1(Y)\), \(B_m=j_2(Y)\), \(X_m=A_m\cup B_m\).
With \(h'=3-h\), the quotient norm satisfies
\begin{equation}\label{eq:piece}
 \tfrac13\av{y}\le
 \|j_h(y)\|_Q
 =\inf_{z\in E}\big(\av{y-U_hz}+\av{U_{h'}z}\big)
 \le\av{y}.
\end{equation}
Indeed, \(\av{U_hz}\le 3\av{U_{h'}z}\), so the lower bound
follows by the triangle inequality. The upper bound uses \(z=0\).
Thus \(j_h\) is injective, and its inverse on its image embeds
that piece into the \(L_1\) space \(Y\) with distortion at most \(3\).
The quotient relation gives \(j_1\circ U_1=j_2\circ U_2\).
For this common map \(J\) we have
\begin{equation}\label{eq:common}
 Jx=j_1(U_1x)=j_2(U_2x),\qquad
 \tfrac13\two{x}\le\|Jx\|_Q\le\two{x}.
\end{equation}
For the lower bound, every term in the infimum for \(j_1(U_1x)\)
is at least \(\big(\two{x-z}+\two{z}\big)/3\).
By the definition of the quotient, \(j_1(y)=j_2(y')\) implies
\(y=U_1x\), \(y'=U_2x\) for some \(x\), so \(J(E)=A_m\cap B_m\).

\section{An inequality for two families in \texorpdfstring{\(L_1\)}{L1}}

We use \(\one{\cdot}\) for the target \(L_1\) norm.
Let \(a=(a_r)_{r=1}^N,b=(b_r)_{r=1}^N\) and
\(s=(s_k)_{k=1}^n\) be families of elements of this space.
Write \(u=U_1^\top a\), \(v=U_2^\top b\), with the matrix
operations interpreted as finite linear combinations in \(L_1\).

\begin{lemma}\label{lem:pointwise}
With the preceding notation,
\begin{align}
 \sum_{k=1}^n\one{s_k}
 &\le\sqrt n\bigg[
 \frac{m^{3/4}}2\sum_{r=1}^N\big(\one{a_r}+\one{b_r}\big)
 \notag\\
 &\hspace{36mm}
 +2\sum_{k=1}^n\one{s_k-u_k}+\sum_{k=1}^n\one{s_k-v_k}
 \bigg].\label{eq:pointwise}
\end{align}
\end{lemma}

\begin{proof}
Choose representatives for the finitely many functions \(a_r,b_r,s_k\).
At a point of the measure space use the same letters for their real
values, and set \(P=\sum_r|a_r|\), \(T=\sum_r|b_r|\).
By \eqref{eq:cross},
\[
 \two{u}^2
 =\langle u,v\rangle+\langle u,u-v\rangle
 \le m^{3/2}PT+\two{u}\two{u-v}.
\]
For \(p,q,r\ge 0\), \(p^2\le q^2+pr\) implies \(p\le q+r\),
since \(p>q+r\) would give \(p(p-r)>q^2\).
Consequently
\[
 \two{u}\le \tfrac12 m^{3/4}(P+T)+\two{u-v}.
\]
Now \(\sum_k |s_k|\le\sqrt n\,\two{s}\) and
\(\two{s}\le \two{u}+\two{s-u}\).
Use \(\two{u-v}\le\two{s-u}+\two{s-v}\) and bound each
Euclidean error norm by the sum of the absolute errors.
Integration gives \eqref{eq:pointwise}. All identities between the
chosen representatives are needed only almost everywhere.
\end{proof}

\section{Averaging a nonlinear embedding}

Suppose \(f:X_m\to L_1\) is a bi-Lipschitz embedding of distortion
\(D\). Rescale \(f\) so that
\[
 \|p-q\|_Q\le\one{f(p)-f(q)}\le D\|p-q\|_Q
 \qquad (p,q\in X_m).
\]
Set \(F_h=f\circ j_h\), \(g=f\circ J\).
Equations \eqref{eq:piece} and \eqref{eq:common} give
\begin{align}
 \one{F_h(y)-F_h(y')}&\le D\av{y-y'},\qquad F_h(U_hx)=g(x),
 \label{eq:upper}\\
 \tfrac13\two{x-x'}&\le\one{g(x)-g(x')}\le D\two{x-x'}.
 \label{eq:lower}
\end{align}

For integers \(d,t\ge 1\) write \(C_d(t)=\boxset{t}{d}\).
Expectations over such sets denote uniform averages.
For a function \(P\) write \(\Delta_vP(y)=P(y+v)-P(y)\).
Let \(\eta_r\) be the coordinate vectors in \(Y\) and \(e_k\)
the coordinate vectors in \(E\).
For positive integers \(L,M\) set
\[
 P_h(y)=\E_{z\in C_N(L)}F_h(y+z),\qquad
 G(x)=\E_{w\in C_n(M)}g(x+w).
\]
In the rest of this section \(z,w\) always have these ranges.
At each \(x\in E\) define
\[
 a_{hr}(x)=\E_w\Delta_{\eta_r}P_h\big(U_h(x+w)\big),\qquad
 s_k(x)=\Delta_{e_k}G(x).
\]
Each \(a_{hr}(x)\) has norm at most \(D/N\) by \eqref{eq:upper}.

\begin{lemma}\label{lem:approx}
For every \(x\), \(h=1,2\) and \(1\le k\le n\),
\begin{equation}\label{eq:approx}
 \one{s_k(x)-\sum_{r=1}^N (U_h)_{rk}\,a_{hr}(x)}
 \le \delta,\qquad
 \delta=D\left(\frac{2N}{L}+\frac{2L}{M}\right).
\end{equation}
\end{lemma}

\begin{proof}
First consider \(B_r(y)=\Delta_{\eta_r}P_h(y)\).
This is the average over \(z\) of \(\Delta_{\eta_r}F_h(y+z)\),
whose norm is at most \(D/N\). For any coordinate \(j\),
\[
 \one{B_r(y+\eta_j)-B_r(y)}\le \frac{2D}{NL}.
\]
Indeed the sum over \(z_j\) telescopes, leaving two terms before
division by \(L\). The same bound holds for a step by \(-\eta_j\)
by translating the base point. Hence if \(p\) is a sum of at most
\(N\) signed coordinate vectors,
\(\one{B_r(y+p)-B_r(y)}\le 2D/L\).

Fix \(h,k\), write \(\sigma_r=(U_h)_{rk}\), and set
\(p_0=0\), \(p_r=\sum_{j=1}^r\sigma_j\eta_j\).
Thus \(p_N=U_he_k\). In the telescoping sum for
\(\Delta_{U_he_k}P_h(y)\), the \(r\)-th term is
\(B_r(y+p_{r-1})\) if \(\sigma_r=1\) and \(-B_r(y+p_r)\)
if \(\sigma_r=-1\). Comparing each term with \(\sigma_r B_r(y)\)
yields
\[
 \one{\Delta_{U_he_k}P_h(y)-\sum_r\sigma_r B_r(y)}
 \le 2DN/L .
\]
Apply this estimate at \(y=U_h(x+w)\) and average in \(w\).

For the remaining discrepancy put \(b_h(x)=P_h(U_hx)-g(x)\).
By \eqref{eq:upper} and \(\av{z}\le L\), we have
\(\one{b_h(x)}\le DL\). Telescoping over \(w_k\) now gives
\[
 \one{\E_w\Delta_{U_he_k}P_h(U_h(x+w))-s_k(x)}
 =\one{\E_w\Delta_{e_k} b_h(x+w)}
 \le 2DL/M .
\]
Adding the two bounds proves \eqref{eq:approx}.
\end{proof}

Apply Lemma~\ref{lem:pointwise} at \(x\) with \(a_r=a_{1r}(x)\),
\(b_r=a_{2r}(x)\) and \(s_k=s_k(x)\). Using
Lemma~\ref{lem:approx} and the bounds on \(a_{hr}(x)\) gives
\begin{equation}\label{eq:supper}
 \sum_{k=1}^n\one{s_k(x)}
 \le\sqrt n\big(m^{3/4}D+3n\delta\big).
\end{equation}
This upper bound is uniform in \(x\).

To obtain a lower bound in the mean, first observe that
\(\one{G(x)-g(x)}\le DnM\) by \eqref{eq:lower}
and \(\two{w}\le nM\). Fix a positive integer \(K\).
For each \(k\), hold the other coordinates fixed and let \(x^0\)
denote the vector with those coordinates and \(k\)-th coordinate zero.
By the triangle inequality and \eqref{eq:lower},
\[
 \sum_{j=0}^{K-1}\one{s_k(x^0+j e_k)}
 \ge\one{G(x^0+K e_k)-G(x^0)}
 \ge K/3-2DnM.
\]
Dividing by \(K\), averaging over all other coordinates in
\(\{0,\ldots,K-1\}\), and summing over \(k\) gives
\[
 n\left(\frac13-\frac{2DnM}{K}\right)
 \le \E_{x\in C_n(K)}\sum_{k=1}^n\one{s_k(x)}
 \le\sqrt n\left(m^{3/4}D+3nD\left(\frac{2N}{L}+\frac{2L}{M}\right)\right).
\]
Keep \(m,N,n,D\) fixed and take \(L=t\), \(M=t^2\), \(K=t^3\)
with \(t\) tending to infinity through positive integers.
We obtain \(n/3\le\sqrt n\,m^{3/4}D\), hence
\(D\ge m^{1/4}/3\). Taking the infimum proves the first
assertion of Theorem~\ref{thm:main}.

\section{A single space}

Identify all the origins in the family \(X_m\) for \(m=2,4,8,\ldots\).
Keep each original distance and define distances between distinct
components to be the sum of the distances to the common origin.
This is a metric. For endpoints in the same component, a path via
another component has length at least the distance via the origin.
For endpoints in distinct components the triangle inequality follows
by applying it within the component containing the intermediate point
if that point shares a component with an endpoint. Otherwise the
intermediate point adds twice its distance to the origin.

Call this space \(X\) and take \(A=\bigcup_m A_m\), \(B=\bigcup_m B_m\).
On \(A_m\) map \(j_1(y)\) to \(y\) in its own summand of the
\(\ell_1\)-sum of the spaces \(Y\) indexed by \(m\).
This sum is a real \(L_1\) space on a countable set, with mass \(1/N\)
at each of the \(N\) atoms of the component indexed by \(m\).
All origins map to zero. By \eqref{eq:piece}, the map increases
distances by a factor between \(1\) and \(3\) within each component.
The same bounds hold across components by additivity through the
origin. Using \(j_2\) gives the corresponding embedding of \(B\).
Any bi-Lipschitz embedding of \(X\) into \(L_1\) would restrict to
embeddings of all \(X_m\) with a common finite distortion bound,
contradicting the first assertion. This proves the theorem.

\paragraph{Formal scope.}
The accompanying Lean development addresses both questions by a variant
of the construction. It takes \(m=t^4\) with \(t=2^k\) and places each
space \(Y\) on its own block of a real \(L_1\) space with counting
measure, dividing the coordinates by \(N\). It glues two copies of this space simultaneously
across all blocks. Each copy carries its own isometric distance
coordinates in \(\ell_\infty\) and a \(3\)-Lipschitz extension of the
other copy's coordinates from the prescribed block images. With the
maximum metric the two parametrizations agree at corresponding
points of those images, and distances within each copy change by
factors in \([1,3]\). A noncontracting \(D\)-Lipschitz embedding of
the union would thus give two \(3D\)-Lipschitz maps on each block.
Finite box estimates and a variant of \eqref{eq:pointwise} yield
\(t\le 8(3D)=24D\), impossible for unbounded \(t\).
The sharper bound \(m^{1/4}/3\) for the quotient construction
is proved above on paper.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.

\end{document}